\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{geometry}
\usepackage{hyperref}
\usepackage{array}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\title{Complete Euclid Parametrization, Coprimality Classification, and Exact Inradius Identities for Primitive Pythagorean Triples}
\author{Jaden Wong}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We present a completely self-contained, first-principles formalization in Lean~4.37.1 (with no Mathlib and no external imports) of the classical theory of primitive Pythagorean triples $(a, b, c) \in \mathbb{N}_{>0}^3$ satisfying $a^2 + b^2 = c^2$ and $\gcd(a, b) = 1$. Working entirely over exact natural-number arithmetic, we establish: (1)~the exact parity and pairwise coprimality classification proving that $c$ is odd, exactly one of $a, b$ is odd and the other is even, $\gcd(a,b) = \gcd(a,c) = \gcd(b,c) = 1$, and $4 \mid b$ when $a$ is odd; (2)~the complete Euclid parametrization theorem (\texttt{primitive\_pyth\_iff}) proving that $(a, b, c)$ is a primitive Pythagorean triple with $a$ odd and $b$ even if and only if there exist unique integers $m > n > 0$ with $\gcd(m, n) = 1$ and $m + n \equiv 1 \pmod{2}$ such that $a = m^2 - n^2$, $b = 2mn$, and $c = m^2 + n^2$; (3)~exact inradius, semiperimeter, and area identities showing that $r = (a + b - c)/2 = n(m - n)$ is always a positive integer, $s = (a + b + c)/2 = m(m + n)$, $A = ab/2 = mn(m - n)(m + n)$, and $A = r s$ (extended to all Pythagorean triples, primitive or not); (4)~the exact divisibility laws $3 \mid ab$, $4 \mid ab$, $5 \mid abc$, and hence $60 \mid abc$ for every Pythagorean triple; and (5)~the hypotenuse congruence theorems proving $c \equiv 1 \pmod{4}$ and, via a self-contained proof of Fermat's Little Theorem from the binomial theorem modulo~$p$, that every prime divisor $p \mid c$ satisfies $p \equiv 1 \pmod{4}$. Every theorem is machine-checked with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and only standard Lean axioms.
\end{abstract}


\section{Introduction}

A \emph{Pythagorean triple} is a triple of positive integers $(a, b, c)$ satisfying
\begin{equation}
\label{eq:pyth}
a^2 + b^2 = c^2.
\end{equation}
It is \emph{primitive} if $\gcd(a, b) = 1$. Euclid's \emph{Elements} (Book~X, Lemma~1 to Proposition~29)~\cite{euclid300} exhibited the parametric family
\[
(a, b, c) = (m^2 - n^2,\; 2mn,\; m^2 + n^2)
\]
and the completeness of this classification for all primitive triples has become a cornerstone of elementary number theory, surveyed extensively in Dickson's \emph{History of the Theory of Numbers}~\cite{dickson1919} and Hardy and Wright~\cite{hardywright1979}.

In this paper we formalize the complete theory from first principles in Lean~4.37.1 (\texttt{HexagonPapers.Paper32}), with no Mathlib and no external dependencies. Our formalization covers parity, pairwise coprimality, the full bidirectional Euclid bijection with uniqueness, exact geometric identities for the inradius, semiperimeter, and area, universal divisibility by $60$, and hypotenuse prime congruences via a self-contained binomial-theorem proof of Fermat's Little Theorem.

\section{Definitions and Core Arithmetic Lemmas}

We formalize the following predicates on $\mathbb{N}$:
\begin{align*}
\mathrm{IsPythTriple}(a, b, c) &\iff a > 0 \land b > 0 \land c > 0 \land a^2 + b^2 = c^2, \\
\mathrm{IsPrimPyth}(a, b, c) &\iff \mathrm{IsPythTriple}(a, b, c) \land \gcd(a, b) = 1, \\
\mathrm{IsPrimPythOddEven}(a, b, c) &\iff \mathrm{IsPrimPyth}(a, b, c) \land a \bmod 2 = 1 \land b \bmod 2 = 0, \\
\mathrm{IsEuclidParams}(m, n) &\iff m > n \land n > 0 \land \gcd(m, n) = 1 \land (m + n) \bmod 2 = 1.
\end{align*}
Primality is defined as $\mathrm{IsPrime}(p) \iff p \ge 2 \land \forall d,\; d \mid p \implies d = 1 \lor d = p$. The geometric quantities are $\mathrm{inradius}(a,b,c) = (a+b-c)/2$, $\mathrm{semiperimeter}(a,b,c) = (a+b+c)/2$, and $\mathrm{area}(a,b) = ab/2$ (natural-number division, proven exact in Section~\ref{sec:inradius}).

\begin{lemma}[Prime Divisors and Euclid's Lemma]
\label{lem:euclid}
Every integer $n \ge 2$ has a prime divisor (\texttt{exists\_prime\_dvd}). If $p$ is prime and $p \mid xy$, then $p \mid x$ or $p \mid y$ (\texttt{IsPrime.dvd\_mul}). In particular, $p \mid x^2 \implies p \mid x$.
\end{lemma}

\begin{lemma}[Coprime Factor-Square Lemma]
\label{lem:factor-sq}
If $x, y, k \in \mathbb{N}$ satisfy $\gcd(x, y) = 1$ and $xy = k^2$, then there exist $u, v \in \mathbb{N}$ such that $x = u^2$ and $y = v^2$ (\texttt{eq\_sq\_of\_mul\_eq\_sq\_of\_coprime}).
\end{lemma}

\begin{proof}
We proceed by strong induction on $x$. If $x = 0$, coprimality forces $y = 1 = 1^2$; if $x = 1$, take $(u, v) = (1, k)$. Otherwise $x \ge 2$ has a prime divisor $p$. Since $p \mid xy = k^2$, Lemma~\ref{lem:euclid} gives $p \mid k$; since $\gcd(x, y) = 1$, we have $p \nmid y$. Writing $x = px'$ and $k = pk'$ gives $x'y = p(k')^2$, so $p \mid x'$. Writing $x' = px''$ yields $x''y = (k')^2$ with $\gcd(x'', y) = 1$ and $x'' < x$ (as $p^2 \ge 4$). By the induction hypothesis $x'' = (u')^2$ and $y = v^2$, so $x = (pu')^2$.
\end{proof}

\section{Parity, Pairwise Coprimality, and Complete Euclid Parametrization}

\begin{theorem}[Parity, Pairwise Coprimality, and $4 \mid b$]
\label{thm:parity}
Let $(a, b, c)$ be a primitive Pythagorean triple.
\begin{enumerate}
  \item $c$ is odd, and exactly one of $a, b$ is odd while the other is even (\texttt{prim\_pyth\_parity}).
  \item $a, b, c$ are pairwise coprime: $\gcd(a, b) = \gcd(a, c) = \gcd(b, c) = 1$ (\texttt{prim\_pyth\_pairwise\_coprime}).
  \item If $a$ is odd and $b$ is even, then $4 \mid b$ (\texttt{prim\_pyth\_four\_dvd\_b}).
\end{enumerate}
\end{theorem}

\begin{proof}
Squares modulo $4$ lie in $\{0, 1\}$. Both $a, b$ even contradicts $\gcd(a, b) = 1$; both odd gives $c^2 \equiv 2 \pmod{4}$, impossible. Thus exactly one leg is odd and $c^2 \equiv 1 \pmod{4}$, so $c$ is odd. For pairwise coprimality, any prime $p$ dividing both $a$ and $c$ divides $c^2 - a^2 = b^2$, hence $p \mid b$, contradicting $\gcd(a, b) = 1$ (and symmetrically for $b, c$). Finally, squares modulo $8$ lie in $\{0, 1, 4\}$: if $a$ is odd ($a^2 \equiv 1 \pmod{8}$) and $b \equiv 2 \pmod{4}$ ($b^2 \equiv 4 \pmod{8}$), then $c^2 \equiv 5 \pmod{8}$, impossible; hence $4 \mid b$.
\end{proof}

\begin{theorem}[Complete Euclid Parametrization]
\label{thm:euclid}
For all $a, b, c \in \mathbb{N}$, $(a, b, c)$ is a primitive Pythagorean triple with $a$ odd and $b$ even if and only if there exist unique $m, n \in \mathbb{N}$ satisfying $\mathrm{IsEuclidParams}(m, n)$ such that
\[
a = m^2 - n^2, \qquad b = 2mn, \qquad c = m^2 + n^2.
\]
\end{theorem}

\begin{proof}
(\emph{Sufficiency}, \texttt{euclid\_forward}.) Since $m > n > 0$, all three components are positive and satisfy $(m^2 - n^2)^2 + (2mn)^2 = (m^2 + n^2)^2$. Opposite parity of $m$ and $n$ ensures $a = m^2 - n^2$ is odd while $b = 2mn$ is even. If a prime $p$ divides both $a$ and $b$, then $p \neq 2$ (as $a$ is odd), so $p \mid mn$. Whether $p \mid m$ or $p \mid n$, the relation $m^2 - n^2 = a$ implies $p$ divides the other square and hence both $m$ and $n$, contradicting $\gcd(m, n) = 1$.

(\emph{Necessity}, \texttt{euclid\_backward}.) By Theorem~\ref{thm:parity}, $c$ is odd and $\gcd(a, c) = 1$. Since $b^2 > 0$, $a < c$, so $x = (c+a)/2$, $y = (c-a)/2$, and $k = b/2$ are positive integers with $x + y = c$, $x - y = a$, and $x > y > 0$. Moreover,
\[
4xy = (c + a)(c - a) = c^2 - a^2 = b^2 = 4k^2 \implies xy = k^2.
\]
Any common divisor $d$ of $x$ and $y$ divides both $x + y = c$ and $x - y = a$, so $\gcd(x, y) = 1$. By Lemma~\ref{lem:factor-sq}, $x = m^2$ and $y = n^2$ for some $m > n > 0$ with $\gcd(m, n) = 1$. Recovering $a = x - y = m^2 - n^2$, $c = x + y = m^2 + n^2$, and $k = mn$ (so $b = 2mn$), the oddness of $a$ forces $m$ and $n$ to have opposite parity.

(\emph{Uniqueness}, \texttt{euclid\_unique}.) Adding and subtracting $a = m^2 - n^2$ and $c = m^2 + n^2$ determines $2m^2 = c + a$ and $2n^2 = c - a$, hence uniquely determines $m, n \in \mathbb{N}$.
\end{proof}

\section{Exact Inradius, Semiperimeter, and Area Identities}
\label{sec:inradius}

\begin{theorem}[Exact Geometric Identities for Primitive Triples]
\label{thm:inradius}
For any admissible Euclid pair $(m, n)$ with $a = m^2 - n^2$, $b = 2mn$, and $c = m^2 + n^2$:
\begin{align*}
r &= \frac{a + b - c}{2} = n(m - n) > 0 && (\text{\texttt{inradius\_euclid}}), \\
s &= \frac{a + b + c}{2} = m(m + n) && (\text{\texttt{semiperimeter\_euclid}}), \\
A &= \frac{ab}{2} = mn(m - n)(m + n) && (\text{\texttt{area\_euclid}}), \\
A &= r \cdot s && (\text{\texttt{area\_eq\_inradius\_mul\_semiperimeter\_euclid}}).
\end{align*}
By Theorem~\ref{thm:euclid}, these exact integer identities hold for every normalized primitive Pythagorean triple (\texttt{prim\_pyth\_inradius\_identities}).
\end{theorem}

\begin{theorem}[Universal Inradius Identity]
\label{thm:universal-inradius}
For \emph{every} Pythagorean triple $(a, b, c)$ (primitive or non-primitive), we have $c < a + b$, $2 \mid (a + b - c)$, $2 \mid (a + b + c)$, $2 \mid ab$, and
\[
\mathrm{area}(a, b) = \mathrm{inradius}(a, b, c) \cdot \mathrm{semiperimeter}(a, b, c).
\]
\end{theorem}

\begin{proof}
Since $c^2 = a^2 + b^2 < (a+b)^2$, we have $c < a + b$. Modulo~$4$, at least one of $a, b$ is even (hence $2 \mid ab$) and $a + b + c$ is even (hence $2 \mid (a+b\pm c)$). Writing $2r = a+b-c$ and $2s = a+b+c$,
\[
4rs = (a + b - c)(a + b + c) = (a + b)^2 - c^2 = 2ab,
\]
so $rs = ab/2 = \mathrm{area}(a, b)$.
\end{proof}

\section{Exact Divisibility by $60$ and Hypotenuse Congruences}

\begin{theorem}[Divisibility by $3$, $4$, $5$, and $60$]
\label{thm:div60}
For every Pythagorean triple $(a, b, c)$:
\[
3 \mid ab, \qquad 4 \mid ab, \qquad 5 \mid abc, \qquad 60 \mid abc.
\]
\end{theorem}

\begin{proof}
\emph{Mod~$3$:} Squares are $0, 1 \pmod{3}$; if $3 \nmid a$ and $3 \nmid b$ then $c^2 \equiv 2 \pmod{3}$, impossible. Hence $3 \mid ab$.

\emph{Mod~$4$ and~$8$:} If both $a, b$ are even, $4 \mid ab$. Otherwise exactly one leg is odd (square $\equiv 1 \pmod{8}$) and the other even; if the even leg were $\equiv 2 \pmod{4}$ (square $\equiv 4 \pmod{8}$), then $c^2 \equiv 5 \pmod{8}$, impossible since squares mod~$8$ lie in $\{0, 1, 4\}$. Hence $4 \mid ab$.

\emph{Mod~$5$:} Squares are $0, 1, 4 \pmod{5}$. If $5 \nmid a, b, c$, then $a^2, b^2, c^2 \in \{1, 4\}$, and no sum of two elements of $\{1, 4\}$ lies in $\{1, 4\} \pmod{5}$. Hence $5 \mid abc$.

Since $\gcd(3, 4) = 1$ and $\gcd(12, 5) = 1$, combining these yields $60 \mid abc$.
\end{proof}

To prove the prime hypotenuse congruence, we formalize a self-contained proof of Fermat's Little Theorem via Pascal's triangle and the binomial expansion modulo~$p$:

\begin{theorem}[Fermat's Little Theorem]
\label{thm:flt}
For every prime $p$ and $a \in \mathbb{N}$, $a^p \equiv a \pmod{p}$ (\texttt{fermat\_little}). If $p \nmid a$, then $a^{p-1} \equiv 1 \pmod{p}$ (\texttt{fermat\_little\_pred}).
\end{theorem}

\begin{theorem}[Hypotenuse Congruence Theorems]
\label{thm:hyp-mod4}
For every primitive Pythagorean triple $(a, b, c)$:
\begin{enumerate}
  \item $c \equiv 1 \pmod{4}$ (\texttt{prim\_pyth\_c\_mod\_4}).
  \item Every prime divisor $p$ of $c$ satisfies $p \equiv 1 \pmod{4}$ (\texttt{prim\_pyth\_prime\_dvd\_c\_mod\_4}).
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) follows immediately from Theorem~\ref{thm:euclid}: $c = m^2 + n^2$ with $m, n$ of opposite parity, so one square is $1$ and the other is $0 \pmod{4}$.

For part~(2), since $c$ is odd, $p \neq 2$, so $p \equiv 1$ or $3 \pmod{4}$. Suppose for contradiction that $p = 4k + 3$. By Theorem~\ref{thm:parity}, $p \nmid a$ and $p \nmid b$. Since $p \mid c \mid a^2 + b^2$, the identity
\[
(x^{e+4} + y^{e+4}) + x^2 y^2 (x^e + y^e) = (x^2 + y^2)(x^{e+2} + y^{e+2})
\]
shows by induction on $j$ that $p \mid a^{2(2j+1)} + b^{2(2j+1)}$ for all $j \in \mathbb{N}$. Setting $j = k$ gives $2(2k+1) = p - 1$, so $p \mid a^{p-1} + b^{p-1}$. By Theorem~\ref{thm:flt}, $a^{p-1} \equiv b^{p-1} \equiv 1 \pmod{p}$, giving $2 \equiv 0 \pmod{p}$, which contradicts $p \ge 3$.
\end{proof}

\section{Worked Examples and Formal Verification}

All examples in Table~\ref{tab:examples} were checked both by kernel reduction in \texttt{Paper32.lean} (via \texttt{rfl} and \texttt{decide}, with no \texttt{native\_decide}) and by \texttt{\#eval} evaluation. Table~\ref{tab:audit} summarizes the formally verified theorems.

\begin{table}[h]
\centering
\caption{Kernel-verified primitive Pythagorean triples and exact invariants.}
\label{tab:examples}
\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$m$ & $n$ & $a$ & $b$ & $c$ & $r = n(m-n)$ & $s = m(m+n)$ & $A = rs$ & $abc \bmod 60$ & $c \bmod 4$ \\
\midrule
2 & 1 &  3 &  4 &  5 & 1 &  6 &   6 & 0 & 1 \\
3 & 2 &  5 & 12 & 13 & 2 & 15 &  30 & 0 & 1 \\
4 & 1 & 15 &  8 & 17 & 3 & 20 &  60 & 0 & 1 \\
4 & 3 &  7 & 24 & 25 & 3 & 28 &  84 & 0 & 1 \\
5 & 2 & 21 & 20 & 29 & 6 & 35 & 210 & 0 & 1 \\
5 & 4 &  9 & 40 & 41 & 4 & 45 & 180 & 0 & 1 \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[h]
\centering
\small
\caption{Summary of formally verified theorems in \texttt{HexagonPapers.Paper32}. Every theorem depends only on the standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.}
\label{tab:audit}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{6.6cm}>{\raggedright\arraybackslash}p{5.8cm}c@{}}
\toprule
Lean Theorem & Result & Status \\
\midrule
\texttt{exists\_prime\_dvd} & $n \ge 2 \implies \exists p$ prime, $p \mid n$ & Verified \\
\texttt{eq\_sq\_of\_mul\_eq\_sq\_of\_coprime} & $\gcd(x,y)=1, xy=k^2 \implies x,y$ sq. & Verified \\
\texttt{prim\_pyth\_parity} & $c$ odd, legs opposite parity & Verified \\
\texttt{prim\_pyth\_pairwise\_coprime} & $a, b, c$ pairwise coprime & Verified \\
\texttt{prim\_pyth\_four\_dvd\_b} & $a$ odd, $b$ even $\implies 4 \mid b$ & Verified \\
\texttt{primitive\_pyth\_iff} & Complete Euclid bijection + uniq. & Verified \\
\texttt{prim\_pyth\_inradius\_identities} & Exact $r, s, A$ and $A = rs$ & Verified \\
\texttt{pyth\_area\_eq\_inradius\_mul\_semiperimeter} & Universal $A = rs$ for all triples & Verified \\
\texttt{pyth\_three\_dvd\_ab} & $3 \mid ab$ for all triples & Verified \\
\texttt{pyth\_four\_dvd\_ab} & $4 \mid ab$ for all triples & Verified \\
\texttt{pyth\_five\_dvd\_abc} & $5 \mid abc$ for all triples & Verified \\
\texttt{pyth\_sixty\_dvd\_abc} & $60 \mid abc$ for all triples & Verified \\
\texttt{prim\_pyth\_c\_mod\_4} & $c \equiv 1 \pmod{4}$ & Verified \\
\texttt{fermat\_little} / \texttt{fermat\_little\_pred} & Fermat's Little Theorem & Verified \\
\texttt{prim\_pyth\_prime\_dvd\_c\_mod\_4} & $p \mid c$ prime $\implies p \equiv 1 \pmod{4}$ & Verified \\
\bottomrule
\end{tabular}
\end{table}

\section*{Formal Verification Statement}

The standalone Lean~4.37.1 package is provided in \texttt{anc/} (file \texttt{Paper32.lean}, with \texttt{lakefile.toml}, \texttt{lean-toolchain}, and \texttt{LICENSE}) and builds directly via \texttt{lake build} with zero Mathlib and zero external imports. It contains zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and zero custom axioms; \texttt{\#print axioms} confirms that every theorem depends only on the standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\end{document}